\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A common irrationality exponent for block images of a morphic word},pdfauthor={Trevor Cappallo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\kk}{\mathcal C}
\newcommand{\ph}{\varphi}
\newcommand{\om}{\omega}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\hh}{H_\infty}
\newcommand{\htb}{\mathrm{ht}_b}
\newcommand{\wt}{\overline w}
\newcommand{\eps}{\varepsilon}

\title[A common irrationality exponent]{A common irrationality exponent for block images\\ of a morphic word}
\author{Trevor Cappallo}
\date{December 13, 2026}
\subjclass[2020]{Primary 11J82. Secondary 11A63, 11J61, 68R15}
\keywords{Irrationality exponent, morphic word, rational approximation, Hankel determinants, Mahler equation}
\begin{document}
\begin{abstract}
Concatenate the successive images of $01$ under the substitution
$0\mapsto100$, $1\mapsto1001$. Replace the two letters of the
resulting word by arbitrary nonempty digit blocks in any integer
base. All irrational numbers obtained in this way have one common
irrationality exponent $\Lambda$. We prove that
$\Lambda\in\mathbb Q(\sqrt2)$ and $2\le\Lambda<2.000389$.
We identify $\Lambda$ with a weighted rational approximation
exponent of a bivariate series. A descent gives an algorithm to
compute $\Lambda$ to arbitrary precision and a finite witness for
any strict excess over two. We also determine the limiting
nullities of associated Hankel matrices. These yield a criterion
for $\Lambda=2$ in terms of recovering a distribution of
starting positions from counts of ones. The equality remains open.
\end{abstract}
\maketitle

\section{One exponent for all block lengths}

For an irrational real number $\xi$, let $\mu(\xi)$ be the supremum
of the $\tau$ for which $|\xi-p/q|<q^{-\tau}$ holds for infinitely
many reduced fractions with $q>0$. Consider the substitution and
the binary word
\[
   \ph(0)=100,\qquad \ph(1)=1001,\qquad
   \om=\prod_{j\ge0}\ph^j(01)=01\,1001001\,\cdots .
\]
The product denotes concatenation, so $\om=01\ph(\om)$. Set
$\xi_\om=\sum_{i\ge0}\om_i2^{-i-1}$ and $\Lambda=\mu(\xi_\om)$.

\begin{theorem}[Common exponent]\label{common}
Let $b\ge2$ be an integer. Let $\psi$ send $0$ and $1$ to nonempty
strings of base-$b$ digits, extended by concatenation. If a tail of
the fractional expansion of an irrational number $\xi$ in base $b$
equals $\psi(\om)$, then $\mu(\xi)=\Lambda$. Moreover
\[
 \Lambda\in\Q(\sqrt2),\qquad
 2\le\Lambda\le 2+\frac{3\sqrt2-3}{3201-\sqrt2}<2.000389 .
\]
There is an algorithm giving arbitrarily close upper and lower
bounds on $\Lambda$. If $\Lambda>2$, it determines $\Lambda$
exactly after finitely many steps.
\end{theorem}

For fixed block lengths and base, the digits inside the blocks
enter through a rational affine change of variable. The main
issue is independence of the two lengths and the base.
Under substitution the two lengths grow together and their
ratio tends to $\sqrt2$. This leads to a degree function on
Laurent monomials in two variables, with weights $1$ and
$\sqrt2$. The first step is to prove that the weighted
approximation problem captures every sufficiently good rational
approximation to the real number.

\subsection*{Two ways to detect a strict excess}
The descent in Section~\ref{section:descent} gives a test using
a single pair of Laurent polynomials. A different test uses only
the letters of $\om$. Fix $n$ and choose a random position $I$
in $\{0,\ldots,n-1\}$. For each $1\le j<n$ record the distribution
of the number of ones in the length-$j$ block starting at $I$.
The distributions are supplied separately. Theorem~\ref{recovery}
shows that they determine the law of $I$ for every $n$ if and
only if $\Lambda=2$.

The link between the tests is quantitative. If $D(n)$ is the
nullity over $\Q$ of $(\om_{i+j})_{0\le i,j<n}$, then
\[
                  \limsup_{n\to\infty}\frac{D(n)}n
                         =1-\frac2\Lambda .
\]
The same limit superior holds for the dimension of the space
of signed relations between the count distributions, divided
by $n$. In fact the two normalized dimensions have the same
limits along sequences with a fixed limiting phase in
$\log_{2+\sqrt2} n$.

\subsection*{Application to digit complexity}
The choice of $\om$ comes from the classification in \cite{C}.
For a one-sided word $x$ let $p_x(n)$ count its distinct
length-$n$ factors and put $\rho(x)=\limsup_n p_x(n)/n$.
For the fractional digit strings of numbers with $\mu=2$,
allowing all integer bases, \cite[Corollary 1.3]{C} gives an
attained minimum of either $\kk=(21+5\sqrt2)/17$ or $5/3$.
Every such string below $5/3$ has a tail $\psi(\om)$.
Theorem~\ref{common} therefore forces $\Lambda=2$ if the
smaller minimum occurs. Conversely, if $\Lambda=2$ the binary
digits of $\xi_\om$ realize $\kk$ by \cite[Theorem 1.1]{C}.
This application is the only use of the classification.

\subsection*{Method of proof}
For one-variable Mahler equations, work of Badziahin \cite{B} and
Rajchert \cite{R} relates the approximation of values to rational
approximation of functions. Here we work with the series of
prefix counts in Section~\ref{section:series}. The height bound
of Corvaja and Zannier \cite{CZ} enters the passage from
functions to numbers in Section~\ref{section:transfer}.

Section~\ref{section:descent} establishes an exact height
recurrence and proves the field assertion. Sections~\ref{profile}
and~\ref{counts} establish the Hankel and recovery results.
Appendix~\ref{projection} gives the algorithm and the
computer-assisted bound. The common exponent and the two
criteria for equality are independent of the numerical calculation.

\section{A series and its rational approximants}\label{section:series}
For $i\ge0$ let $u_i,v_i$ count zeros and ones before position $i$
in $\om$, starting at position zero. Set
\[
 F=\sum_{\om_i=1}X^{u_i}Y^{v_i},\qquad
 G=\sum_{\om_i=0}X^{u_i}Y^{v_i},\qquad (1-X)G+(1-Y)F=1 .
\]
The identity telescopes. Fix an integer base $b\ge2$ and put
$m=|\psi(0)|$, $n=|\psi(1)|$. Let
$x_0=(b^{-m},b^{-n})$. The fractional value of $\psi(\om)$ is
$c_0G(x_0)+c_1F(x_0)$, with $c_0,c_1$ the fractional values of
the blocks. This is a rational affine function of $F(x_0)$, of
nonzero slope whenever the value is irrational. A finite prefix
and an integer part also give such a change. The exponent is
preserved, since the map and its inverse multiply denominators by
at most fixed factors.

In fact every $F(x_0)$ is irrational. The blocks $0^m,10^{n-1}$
give $F(x_0)/b$. Distances between successive ones are $n+jm$,
where $j$ counts intervening zeros in $\om$. An eventually periodic
expansion would give an eventually periodic sequence of these counts,
hence an eventually periodic $\om$. This is impossible. In
$\ph(\om)$ the copies of $100$ mark precisely the starts of
blocks. A least eventual period would give one at most a third as
large after decoding. Also $F$ is not rational over $\Q(X,Y)$.
Otherwise its diagonal $F(X,X)$ would be rational, making its
zero-one coefficient sequence ultimately periodic by a fixed
linear recurrence. A denominator vanishing on the diagonal would
force the numerator to vanish there too, contrary to coprimality.

Write $\sigma=(U,V)=(X^2Y,X^2Y^2)$ and $\widehat L=L\circ\sigma$.
The prefix $01$ contributes $X$, and each substituted block starts
with a one. A block for $1$ adds another at relative weight $U$.
Hence $F=X+XY(\widehat G+(1+U)\widehat F)$, or
\begin{equation}\label{rec}
 F=A+B\widehat F,\qquad
 A=X+\frac{XY}{1-U},\qquad B=\frac{X^3Y^3(1-X^2)}{1-U}.
\end{equation}
Use the constants and weights
\[
 a=\sqrt2,\quad s=1+a,\quad \lambda=2+a,\qquad
 w(i,j)=i+aj,\quad \wt(i,j)=i-aj.
\]
Substitution scales these weights by $\lambda$ and $2-a$ respectively.
On a nonzero Laurent polynomial $L$ write $v(L)$ for the least
and $d(L)$ for the greatest $w$ of its monomials. Irrationality
of $a$ makes both extreme terms unique, so both functions are
additive on products. The valuation $v$ extends to quotients and
series with finitely many terms below any fixed weight.

For $R\in\Q(X,Y)$ put $t(R)=v(F-R)$. We use only approximants
with $t(R)>1$ unless indicated. Write $R=N/D$ in relatively prime
Laurent polynomials, shifting by a common monomial to give
$v(D)=0$. Then $v(N)=1$, and the height
\[
             h(R)=\max\{d(N),d(D)\}
\]
is well defined. In an unnormalized representation take the span
of the weights occurring in the pair. Cancelling a common factor
can only decrease this span. Two distinct approximants satisfy
\begin{equation}\label{sep}
 \min\{t(R),t(S)\}\le v(R-S)\le h(R)+h(S)
\end{equation}
by cross multiplication. The transformation $T(R)=A+B\widehat R$
satisfies
\begin{equation}\label{lift}
 t(T(R))=\lambda t(R)+3s,\qquad h(T(R))\le\lambda h(R)+3s+2.
\end{equation}
Indeed a denominator is $(1-U)\widehat D$ and the numerator is
$X(1+Y-U)\widehat D+X^3Y^3(1-X^2)\widehat N$.
The first identity follows directly from \eqref{rec} and is valid
for arbitrary rational $R$. Applying \eqref{sep} to $R,T(R)$,
which have unequal orders, gives $t(R)\le (1+\lambda)h(R)+3s+2$.

\begin{lemma}\label{approx}
For every sufficiently large real $L$ there is a reduced approximant
$R=N/D$ with
\[
 v(D)=0,\quad h(R)\le L,\quad t(R)-h(R)\ge L-C_0,\quad
                     |\wt|=O(L)\ \text{on both supports},
\]
where $C_0$ and the implied constant are absolute.
\end{lemma}
\begin{proof}
All prefix monomials have $-5\le\wt\le1$. A prefix of length at
least two consists of $01$, the image of a shorter prefix and a
proper block prefix. Its conjugate weight is
$1-a+(2-a)\wt_{\rm old}+\delta$ with
$\delta\in\{0,-a,1-a,2-a\}$. These maps preserve $[-5,1]$.

Allow unknown coefficients of $D$ at all lattice points in
$0\le w\le L$, $|\wt|\le L$. Require $DF$ to vanish for
$L<w<2L-C_0$. Only $|\wt|\le L+5$ can occur there. A rectangle
in these coordinates contains its area divided by $2a$ lattice
points up to an error bounded by a constant times its perimeter
plus one, by counting unit squares meeting the boundary in the
original coordinates. Thus the excess of variables over equations
is at least
\[
 \frac{2L^2-2(L-C_0)(L+5)}{2a}-O(L).
\]
The error constant is independent of $C_0$ for $L>C_0$. Fix $C_0$
large enough and take a nonzero rational solution. Let $N$ be the
part of $DF$ of weight at most $L$. With $\delta=v(D)$, the first
term of weight $\delta+1\le L+1$ must be in $N$. Reduction and
normalization give $h\le L-\delta$ and $t\ge2L-C_0-\delta$.
The combined span of $\wt$ cannot increase, by additivity of its
extremes on products. The normalized denominator contains the origin.
\end{proof}

\section{From functions to real numbers and back}\label{section:transfer}
\begin{proposition}\label{transfer}
For every $b,m,n$ as above,
\begin{equation}\label{limsup}
 \mu(F(x_0))=\Lambda_*:=
       \limsup_{h(R)\to\infty}\frac{t(R)}{h(R)},\qquad
                     2\le\Lambda_*<\infty .
\end{equation}
\end{proposition}
\begin{proof}
Finiteness follows from \eqref{lift} and \eqref{sep}.
Lemma~\ref{approx} supplies approximants with unbounded heights
and gives the lower bound two for the limsup.

\emph{Specialization.} Set $x_k=(b^{-m_k},b^{-n_k})=\sigma^k(x_0)$.
Then
\[
 (m_{k+1},n_{k+1})=(2m_k+n_k,2m_k+2n_k),\qquad
 n_k/m_k\to a,\quad m_{k+1}/m_k\to\lambda.
\]
For a reduced rational $p/q$ put
$\htb(p/q)=\log_b\max(|p|,q)$, where $q>0$.
For each fixed $R$ we claim
\begin{equation}\label{spec}
 \frac{-\log_b|F(x_k)-R(x_k)|}{m_k}\longrightarrow t(R),
 \qquad \frac{\htb(R(x_k))}{m_k}\longrightarrow h(R).
\end{equation}
For the first limit use the unique first terms of $DF-N$ and $D$.
After any of the finitely many shifts from $D$, the specialization
weights of successive prefix monomials grow by at least
$\min(1,n_k/m_k)$ in units of $m_k$. Thus a geometric bound makes
the tails negligible. For the height upper bound clear the powers
of $b$ through the largest specialized monomial exponent, along
with a fixed coefficient denominator.

For the lower bound we apply Corvaja and Zannier
\cite[Main Theorem, inequality (1.4)]{CZ}. We give the change of
coordinates since the exponents may be negative. On the exponent
columns apply a fixed sufficiently large power $J$ of
$\left(\begin{smallmatrix}1&2\\1&1\end{smallmatrix}\right)$.
This matrix is unimodular, has left eigenvector $(1,a)$ with
eigenvalue $s$, and has a positive right eigenvector for $s$.
It therefore sends every nonzero exponent of our normalized pair
into the positive quadrant after sufficiently many iterations.
Indeed they all have positive $w$. The transformed numerator and
denominator are coprime polynomials, since the change is a Laurent
automorphism and $D$ has a constant term.

At the same time replace $(m_k,n_k)^{\mathsf T}$ by
$J^{-\mathsf T}(m_k,n_k)^{\mathsf T}$, preserving every monomial
value. The new points belong to the group generated by $(b,1)$
and $(1,b)$. They eventually avoid any fixed finite union of
translates of proper subtori. A fixed nontrivial character would
otherwise be constant along a subsequence, whereas every nonzero
integral linear combination of $m_k,n_k$ tends to infinity in
absolute value. The cited theorem bounds the logarithmic height
below by $1-\eps$ times the greatest monomial height, for any
$\eps>0$ and all sufficiently large $k$. That maximum in base
$b$ is $(h(R)+o(1))m_k$, proving \eqref{spec}.

\emph{Transport to the original point.} Iterate \eqref{rec} to write
$\xi=F(x_0)=\alpha_k+\beta_kF(x_k)$ with rational coefficients.
Set $z_k=\alpha_k+\beta_kR(x_k)$. Then
\begin{equation}\label{real}
 \frac{-\log_b|\xi-z_k|}{m_k}=t(R)+3+o(1),\qquad
 \left|\frac{\htb(z_k)}{m_k}-h(R)\right|\le K+o(1),
\end{equation}
where $K$ is independent of $R$. Indeed
$\sum_{j<k}(m_j+n_j)=m_k-m_0$ and the product of the factors
$(1-b^{-2m_j})/(1-b^{-m_{j+1}})$ converges to a positive limit.
This gives $-\log_b|\beta_k|=3(m_k-m_0)+O(1)$. Each affine
step $z\mapsto A(x_j)+B(x_j)z$ and its inverse increase logarithmic
height by at most a constant times $m_j+n_j$, by clearing their
coefficient denominators. Summation gives the height estimate.
For convergent rational approximations, logarithmic height differs
from the logarithm of the denominator by $O(1)$. Thus each $R$
gives $\mu(\xi)\ge (t(R)+3)/(h(R)+K)$, proving one direction.

\emph{Excluding better approximations.} Suppose
$2<\tau<\mu(\xi)$ and fix $0<\kappa<\tau-2$. Choose a large
integer $M$. For each sufficiently good reduced fraction $p/q$
with $|\xi-p/q|<q^{-\tau}$, take the last $k$ for which
$d=(\log_b q)/m_k\ge M$. Then $k\to\infty$ and $M\le d\le4M$
for large $q$. Pass to an infinite subsequence on which
$L=\lceil(1+\kappa)d\rceil$ is fixed. Use the \emph{same}
approximant of Lemma~\ref{approx} throughout this subsequence.

Since $h=h(R)\le L$ and $t=t(R)\ge h+L-C_0$, both
$\tau d$ and $t+3$ exceed $d+h+K$ by a fixed positive margin
for large enough $M$. By \eqref{real} this forces $p/q=z_k$.
Indeed distinct fractions differ by at least the reciprocal of
the product of their denominators. Hence $h\ge d-K-o(1)$ and
$t+3\ge\tau d-o(1)$. Letting $M$ tend to infinity gives
$\Lambda_*\ge\tau/(1+\kappa)$. Now let $\kappa$ decrease to zero.
This proves the converse, including when $\mu(\xi)=2$ by the
already proved lower bound for $\Lambda_*$.
\end{proof}

\section{An exact height and descent}\label{section:descent}

We now have a common exponent $\Lambda=\Lambda_*$. To study the
limsup in \eqref{limsup}, we need the constant terms in the height
change under $T$. They simplify if both letters of the word
are treated explicitly.

\subsection{Changing the numerator and denominator}
Write a rational approximant with $t>1$ uniquely up to a scalar as
\begin{equation}\label{coordinates}
 R=P/Q,\qquad Q=(1-X)C+(1-Y)P,\qquad
 (C,P)=1,\quad v(C)=0,\quad v(P)=1 .
\end{equation}
Here $(C,P)=1$ means coprimality in the Laurent polynomial ring.
Indeed use $P/C=(1-X)R/(1-(1-Y)R)$ and normalize. Then $v(Q)=0$
and $t=v(CF-PG)$. Define
\[
      H(R)=\max\{d(C)+2,\ d(P)+\lambda/2\}.
\]
In passing from $(P,Q)$ to $(N,D)$ the only possible cancellation
is a factor $1-X$. Conversely, to obtain $(C,P)$ one can reduce
$(D-(1-Y)N,(1-X)N)$. These formulas show $|h-H|\le4$.

\begin{lemma}\label{exactheight}
Put $e(R)=1$ if $Q(Z,Z^2)=0$ identically in $Z$, and $e(R)=0$
otherwise. Then
\[
 H(T(R))=\lambda H(R)-e(R),\qquad
 t(T(R))+3=\lambda(t(R)+3).
\]
Moreover $e(T^j(R))=0$ for all sufficiently large $j$.
\end{lemma}
\begin{proof}
Using \eqref{rec} and \eqref{coordinates}, the unreduced pair
for the new approximant is
\begin{equation}\label{matrix}
 \binom{C'}{P'}=
 \begin{pmatrix}
   1-U+XY^2+V&1+XY^2\\
   X-XU+XY&X+XY
 \end{pmatrix}
 \binom{\widehat C}{\widehat P}.
\end{equation}
Indeed $(1-X)C'+(1-Y)P'=\widehat Q$ and $P'/\widehat Q=T(R)$.
The two inputs on the right are still coprime. Over an algebraic
closure the original pair has at most finitely many common zeros
in the torus, and $\sigma$ has finite fibers. Thus the pullbacks
have no common curve. The determinant is $X^3Y^3(1+X)$, so a
common nonunit factor of the outputs can only be $1+X$, once.
At $X=-1$ the lower row gives
$-C(Y,Y^2)-(1+Y)P(Y,Y^2)$, which vanishes exactly when
$Q(Y,Y^2)=0$. In this case the upper output vanishes there too.
The minimum weights of the outputs are $0,1$, unchanged by division.

Writing $c=d(C)$ and $p=d(P)$ gives
\[
 d(C')=\max\{2s+\lambda c,\,2s-1+\lambda p\},\qquad
 d(P')\le d(C')-(a-1).
\]
There is no tie in the maximum because $1/\lambda$ is not in
$\Z[a]$. Hence $d(C')+2=\lambda H(R)$ and this term dominates
$d(P')+\lambda/2$. Cancelling $1+X$ when present subtracts one
from both degrees. This proves the height identity. The assertion
about $t$ follows from \eqref{lift}.

The denominator of the new pair is $\widehat Q/(1+X)^{e(R)}$.
Therefore $e(T^j(R))=1$ requires $Q$ to vanish on the entire
curve $\sigma^j(Z,Z^2)$. These curves are distinct. The ratios
of the two exponents, starting at $2$, iterate
$z\mapsto(2+2z)/(2+z)$ and decrease strictly to $a$. A nonzero
Laurent polynomial can vanish on only finitely many such curves,
since at least two of its monomials must coincide there.
\end{proof}

It follows that the limiting normalized height is
\begin{equation}\label{infty}
 \hh(R)=\lim_{j\to\infty}\lambda^{-j}H(T^jR)
       = H(R)-\sum_{j\ge0}\lambda^{-j-1}e(T^jR)
       \in\Q(a).
\end{equation}
The sum is finite and bounded above by $1/s=a-1$. In particular
$\hh>0$, and the quotient
\[
                         L(R)=\frac{t(R)+3}{\hh(R)}
\]
is invariant under $T$. Since $h(T^jR)\to\infty$ and
$t(T^jR)/h(T^jR)\to L(R)$, we have $L(R)\le\Lambda$.
Conversely $L(R)-t(R)/h(R)\to0$ as $h\to\infty$, by the linear
bound after \eqref{lift}. Thus $\Lambda=\sup_R L(R)$.

\subsection{Descent by parity}
Every one in $\om$ has an odd number of preceding zeros. Indeed
the prefix $01$ has one zero and every substituted block has
two, with its ones at the ends. Thus $F(-X,Y)=-F(X,Y)$.

\begin{lemma}\label{parity}
If $R$ is not odd in $X$, then
\[
               t(R)\le 2H(R)-2-(2-a)e(R).
\]
If $R$ is odd in $X$, then $R=T(S)$ for a rational function
$S$, and its reduced representation $N/D$ satisfies
\begin{equation}\label{odd}
 D(-X,Y)=D(X,Y),\quad N(-X,Y)=-N(X,Y),\qquad
             d(D)\le H-1,\quad d(N)\le H-1-a .
\end{equation}
\end{lemma}
\begin{proof}
Let a superscript minus mean evaluation at $(-X,Y)$. The polynomial
$\Delta=PQ^-+P^-Q$ has $v(\Delta)\ge t$ if nonzero, by the
oddness of $F$. Expanding $Q$ gives
\[
 d(\Delta)\le\max\{p+c+1,2p+a\}\le2H-2.
\]
When $e=1$, both $Q$ and $Q^-$ are divisible by $Y-X^2$.
This factor has weight span $2-a$, which further lowers the upper
bound for $v(\Delta)$. This proves the first assertion.

If $\Delta=0$, $(R-A)/B$ is even, hence belongs to
$\Q(X^2,Y)=\Q(U,V)$. This gives the preimage $S$. In the
normalized reduced pair, $D$ is even and $N$ odd, by uniqueness
and the constant term of $D$. In particular $d(D)$ cannot equal
$d(N)+a$, since multiplying by $Y$ leaves the parity of the
$X$-exponent unchanged. Thus
\[
 \max\{d(D),d(N)+a\}=d(D-(1-Y)N)\le c+1\le H-1,
\]
where the middle inequality allows for cancellation of $1-X$
in the pair $(P,Q)$. This proves \eqref{odd}.
\end{proof}

\begin{proposition}\label{algebraic}
The common exponent lies in $\Q(\sqrt2)$. More precisely, if
$\Lambda>2$ then $\Lambda=L(R)$ for a single rational function.
In particular
\begin{equation}\label{witness}
   \Lambda>2\quad\Longleftrightarrow\quad
   t(R)+3>2H(R)\quad\text{for some $R$ with $t(R)>1$.}
\end{equation}
\end{proposition}
\begin{proof}
Suppose $\Lambda>2$ and choose $2<\tau<\Lambda$. Take a sequence
of approximants of unbounded, increasing heights with
$L(R)\to\Lambda$ and $L(R)>\tau$. For large $H$,
\[
           t>\tau(H-1/s)-3>(2+\eta)H
\]
for some fixed $\eta>0$. Lemma~\ref{parity} gives a preimage
$S$ with $t(S)>1$ by \eqref{lift}. We have
$H(S)=(H(R)+e(S))/\lambda$ and $L(S)=L(R)$.

Fix a sufficiently large $M$. Descend while $H>\lambda M$.
This ends in $[M,\lambda M]$, retaining $L>\tau$ and hence,
for $M$ large, $t>(2+\eta/2)h$. Only finitely many rational
functions in this height range can satisfy this last inequality.
For any two distinct ones with $h_1\le h_2$, \eqref{sep} implies
$h_2>(1+\eta/2)h_1$. The descended values thus form a finite set,
one of which equals the limit $\Lambda$. Equation~\eqref{infty}
gives the field assertion, also immediate for $\Lambda=2$.
Finally $t+3>2H$ implies $L>2$. Conversely if $\Lambda>2$,
approximants with $t/h$ bounded away from two on the upper side
satisfy this inequality for large enough $h$.
\end{proof}

Thus the remaining question has an exact formulation. Do all the
pairs in \eqref{coordinates} with $t>1$ satisfy
\begin{equation}\label{question}
 v(CF-PG)+3\le 2\max\{d(C)+2,d(P)+\lambda/2\} \,?
\end{equation}
Equality occurs infinitely often. For instance, $C=1-Y$, $P=X$
give $Q=1-Y$, $t=1+2a$ and $H=2+a$. The denominator never vanishes
identically on any curve $\sigma^j(Z,Z^2)$, so every lift still
gives equality. Appendix~\ref{projection} excludes even an
arbitrarily small violation through $H=3200$ and proves
the numerical bound. Together with the finite algorithm there,
this completes Theorem~\ref{common}.

\section{The dimension of the Hankel kernel}\label{profile}

We next translate the arithmetic question into one about finite
matrices. The scale factor $\lambda$ comes from the substitution.
The shape of the limiting function comes from the separation of
distinct rational approximants.

Write $2b_j+1$ for the number of zeros preceding the $(j+1)$st
one in $\om$. Thus $F=\sum_{j\ge0}X^{2b_j+1}Y^j$.
For positive integers $p,q$ let $D_{p,q}(n)$ be the nullity over
$\Q$ of the Hankel matrix $(f_{i+j})_{0\le i,j<n}$, with
$f_j=[z^j]F(z^p,z^q)$. In particular $f_j=\om_j$ if $p=q=1$.
Let $D_*(n)$ be the nullity of $(u^{b_{i+j}})_{0\le i,j<n}$
over $\Q(u)$ with $u$ indeterminate. Put
\[
 \theta=2-a,\qquad \beta=\frac{\log\lambda}{\log(\lambda s)}
 =0.582152\ldots,\qquad
 \gamma=\frac{\log\lambda}{\log(\lambda s^2)}=0.410589\ldots .
\]

\begin{theorem}\label{profilethm}
There is a nonnegative $1$-Lipschitz function $\mathcal P$ on
$(0,\infty)$ with
\[
 \mathcal P(\lambda x)=\lambda\mathcal P(x),\qquad
 \sup_{x>0}\mathcal P(x)/x=1-2/\Lambda .
\]
On each component $(l,r)$ of its positive set it equals
$\min(x-l,r-x)$. Put
$c=(p+q/a)/2$, $d_0=(p-q/a)/2$, $g=\gcd(p,q)$ and $x=n/c$.
Uniformly in $p,q,n$,
\begin{equation}\label{uniform}
 D_{p,q}(n)/c=\mathcal P(x)+
 O\big(1+(gx/c)^\beta+(|d_0|x/c)^\gamma\big).
\end{equation}
For $c_*=1/(2a)$ we also have
$D_*(n)=c_*\mathcal P(n/c_*)+O(n^\gamma)$.
\end{theorem}

\subsection{Intervals of approximation}
To a pair $(l,r)$ associate the function
$\max(0,\min(x-l,r-x))$, allowing $r\le l$.
For a power series $f$ over a field and a reduced rational
approximant $N/D$ regular at zero, put
\[
 h_1=\max(\deg D,1+\deg N),\qquad M=\operatorname{ord}_0(f-N/D).
\]
Use $-\infty$ for the degree of zero. The nullity of the size-$n$
Hankel matrix of $f$ is the supremum at $n$ of the functions for
\begin{equation}\label{onepairs}
                   (l,r)=(h_1,M+1-h_1).
\end{equation}
Indeed, for $h_1\le j\le\min(n-1,M-n)$ reverse the coefficients of
$D$ from degree $j$ to zero, then pad by zeros to length $n$.
The row products are the coefficients of $Df$ at indices $j$
through $j+n-1$, hence vanish. The last nonzero index is $j$.
Conversely a kernel vector with last index $j$ gives by reversal
a denominator of degree at most $j$ with nonzero constant term.
Taking the part of the product below degree $j$ as numerator gives
order at least $n+j$. All vectors so obtained give the same fraction,
since two with last indices $i,j$ have cross product of degree
at most $i+j-1$ and order at least $n+\min(i,j)$. Reduction
therefore puts every last index in the displayed range for that
one fraction. A basis with distinct last indices proves the formula.

For the two-variable approximants of Section~\ref{section:descent}
take the supremum defining $\mathcal P$ over the pairs
\begin{equation}\label{twopairs}
   (l,r)=\lambda^j\big(\hh(R),t(R)+3-\hh(R)\big),\qquad j\in\Z .
\end{equation}
In either collection any two distinct pairs satisfy
$r_1\le l_2$ or $r_2\le l_1$. For \eqref{onepairs} use
$\min(M_1,M_2)\le h_{1,1}+h_{1,2}-1$ by cross multiplication.
For \eqref{twopairs} lift each approximant $j+k$ times with its
own $j$ and common $k$ large. Coincidence would give identical
pairs. Divide \eqref{sep} by $\lambda^k$ and let $k\to\infty$ to get
$\min(l_1+r_1,l_2+r_2)\le l_1+l_2$.
Thus the positive intervals are disjoint. The scaling and
Lipschitz assertions follow at once, and the maximum ratio to $x$
on a positive interval is $1-2l/(l+r)$. Now use $\sup L(R)=\Lambda$.

In particular, if a chosen pair satisfies $l\le x+E$, $r\ge x-E$,
then every other pair contributes at most $E$ at $x$. This
observation applies even when the chosen pair has $r\le l$.

\subsection{Controlling cancellation}
Take $N,D,h,t$ from Lemma~\ref{approx}. We have $h\gg L$ and
$t=O(L)$ by \eqref{lift} and \eqref{sep}. We claim there is a
second Laurent pair $N',D'$ with $0\le w\le H'=t-h+C_1$,
$|\wt|=O(L)$, $v(D'F-N')\ge t$ and
\begin{equation}\label{cross}
    0\ne J=ND'-N'D,\qquad t\le v(J)\le d(J)\le t+C_1 ,
\end{equation}
where $C_1>C_0$ is an absolute constant. For large $L$ we have
$h\le H'<t$. Allow $D'$ in $0\le w\le H'$, $|\wt|\le L$ and
impose vanishing of $D'F$ for $H'<w<t$. Set $N'$ equal to its
part of weight at most $H'$. The dimension of solutions is at least
\[
 \frac{2LH'-2(L+5)(t-H')}{2a}-O(L)
                =\frac{2L(2H'-t)}{2a}-O(L).
\]
A solution giving $J=0$ is a multiple of $(N,D)$ by coprimality.
The multiplier must have $0\le w\le H'-h$ and $|\wt|\le L$,
by additivity of extremes and the constant term of $D$. These
solutions have dimension at most $2L(H'-h)/(2a)+O(L)$.
The difference is at least $2LC_1/(2a)-O(L)$, with error constants
independent of $C_1$ for $L$ sufficiently large relative to $C_1$.
Choose $C_1$ large. Cross multiplication now gives \eqref{cross}.

\subsection{Projection and comparison}
Start the recurrence for $(m_k,n_k)$ of
Section~\ref{section:transfer} at $(p,q)$. Substituting
$(X,Y)=(z^{m_k},z^{n_k})$ sends a monomial to degree
\begin{equation}\label{projdegree}
                  c\lambda^k w+d_0\theta^k\wt .
\end{equation}
The square of the recurrence matrix is twice an integral
unimodular matrix, and one step increases the gcd by at most
a factor two by the adjugate identity. Hence
$g_k=\gcd(m_k,n_k)\le2^{\lceil k/2\rceil}g$.
Two distinct monomials projecting to the same degree differ by
a nonzero multiple of $(n_k,-m_k)/g_k$ in their exponents.
Their $\wt$-coordinates differ by at least
\[
             (n_k+a m_k)/g_k=2ac\lambda^k/g_k\ge 2c s^k/g .
\]
Choose the least $k\ge0$ satisfying
\[
   (\lambda s)^k\ge K g x/c,\qquad
   (\lambda s^2)^k\ge |d_0|x/c ,
\]
with $K$ a sufficiently large absolute constant. Then
\[
 L=x/\lambda^k\le cs^k/(Kg),\qquad |d_0|\theta^k L\le c\lambda^k,
 \qquad \lambda^k=O\big(1+(gx/c)^\beta+(|d_0|x/c)^\gamma\big).
\]
Since $g/c$ and $|d_0|/c$ are bounded, $L$ tends uniformly to
infinity with $x$. For bounded $x$ the claim follows from the
bounds $0\le D_{p,q}(n)/c,\mathcal P(x)\le x$.

Use the two pairs constructed at this $L$. The supports of both
pairs, $J$, and the entire error $DF-N$ have $|\wt|=O(L)$.
Taking $K$ large prevents collisions within these expressions.
By \eqref{projdegree} the largest degree of the projected pair is
$c\lambda^k h+O(c\lambda^k)$ and the error starts at degree
$c\lambda^k t+O(c\lambda^k)$. The denominator starts between
$-O(c\lambda^k)$ and zero, and the numerator starts at least
at $-O(c\lambda^k)$. The quotient is regular at zero for large
$L$ since the error has large positive order.
By \eqref{cross} the projected $J$ is nonzero with exponent span
$O(c\lambda^k)$. Every common Laurent factor divides it. Removing
the common monomial and cancelling the remaining gcd therefore
costs only $O(c\lambda^k)$ in degree.

Apply the $k$ affine maps of \eqref{rec} in reverse order of the
index to obtain an approximant to $F(z^p,z^q)$. Each step changes
height by at most $O(m_i+n_i)$, using the map and its rational
inverse. The order increases by $3(m_i+n_i)$. Summing gives
\[
        h_1=c\lambda^k h+O(c\lambda^k),\qquad
        M=c\lambda^k t+O(c\lambda^k).
\]
Compare \eqref{onepairs} for this approximant with $c$ times
\eqref{twopairs} for $R=N/D$, $j=k$. Corresponding endpoints
differ by $O(c\lambda^k)$ since $\hh=h+O(1)$. Both left endpoints
are at most $n+O(c\lambda^k)$ and both right endpoints at least
$n-O(c\lambda^k)$ by Lemma~\ref{approx}. The comparison at the
end of the first subsection proves \eqref{uniform}.

For the polynomial matrix work over $\Q(X)$ in the variable $Y$.
Substituting $u=X^2$ and multiplying by $X$ preserves rank and
gives the coefficients of $F$. After $\sigma^k$ the $Y$-degree
is $c_*(\lambda^k w-\theta^k\wt)$. Distinct monomials of the same
$Y$-degree remain distinct in $X$ since the exponent map is
injective. Thus the first restriction on $k$ can be dropped.
Use $c=c_*$, $d_0=-c_*$ and $(\lambda s^2)^k\ge n/c_*$. The
same span argument applies over $\Q(X)$, with each affine step
costing $O(\lambda^i)$ in $Y$-degree. This gives the asserted
$O(n^\gamma)$ error and proves Theorem~\ref{profilethm}.

\subsection{Two consequences}
For either $D=D_{1,1}$ or $D=D_*$ we have
\[
 \limsup_{n\to\infty}\frac{D(n)}n
   =\limsup_{j\to\infty}\frac{D(2^j)}{2^j}=1-\frac2\Lambda .
\]
Indeed $\mathcal P(x)/x$ is continuous and periodic in
$\log_\lambda x$, and $\log_\lambda 2$ is irrational by conjugation.
If $\Lambda>2$, every sufficiently large dilate by $\lambda^k$
of a fixed closed interval inside the positive set, adjusted by
the scale $c$, consists at integer sizes entirely of singular
matrices. If $\Lambda=2$ the nullities are $O(n^\beta)$ and
$O(n^\gamma)$ respectively.

A sparse test follows by taking $q+ap=s^j$ for $j\ge1$. Here
$g=1$, $c=p+O(1/p)$ and $d_0=O(1/p)$ by taking norms. Then
\[
 D_{p,q}(p^2)=p\mathcal P(p)+O(p),\qquad
 \limsup_{j\to\infty} D_{p,q}(p^2)/p^2=1-2/\Lambda .
\]
Indeed $p=(s^j-(-1/s)^j)/(2a)$, and $\log_\lambda s$ is
irrational by the distinct absolute norms of $s$ and $\lambda$.
Only $O(p)$ antidiagonals are occupied, at indices
$p(2b_i+1)+qi<2p^2$.

\section{Recovering a distribution of starting positions}\label{counts}

Write $\om[i,i+j)=\om_i\cdots\om_{i+j-1}$, with the empty block
when $j=0$.

Let $I$ have an unknown distribution on $\{0,\ldots,n-1\}$.
We observe, separately for each $1\le j<n$, the law of the number
of ones in $\om[I,I+j)$. No joint probabilities are given.

\begin{theorem}\label{recovery}
The observations determine the law of $I$ for every $n$ if and
only if $\Lambda=2$. The first three moments of each count convey
the same information. A single failure at size $n$ implies
\begin{equation}\label{count1}
             \Lambda\ \ge\ 2+\frac{3-2\sqrt2}{1+\sqrt2(n-1)} .
\end{equation}
\end{theorem}

Here is a matrix formulation. Put \(s_i=\sum_{l<i}\omega_l\) and
\[
     A(i,j)=s_{i+j}-s_i,\qquad
     V_n=\left\{v\in\mathbb Q^n:
        \sum_{i<n} v_i T^{A(i,j)}=0\quad(0\le j<n)\right\},
\]
with \(T\) indeterminate. The \(j=0\) equation says \(\sum_i v_i=0\). Comparing coefficients gives a binary matrix with rows indexed by starts and columns by pairs (length, count). We have \(V_n=0\) exactly when the distribution is recoverable. A nonzero real relation implies a rational one by elimination. Clearing denominators and separating signs gives two distinct multisets of starts with equal cardinality and identical count multisets at each length, and normalization gives two probability distributions.

In fact \(V_n\) has the same limiting dimension profile as the whole kernel of the ordinary Hankel matrix \((\omega_{i+j})_{i,j<n}\). In particular
\begin{equation}\label{count2}
               \limsup_{n\to\infty}\frac{\dim V_n}{n}=1-\frac2\Lambda .
\end{equation}

We prove the quantitative lower bound first. We then use
the profile to show why every strict excess over two produces
failures of recovery.

\subsection{Two boundary estimates}
The $(j+1)$st one is at $p_j=1+j+2b_j$. The differences
$b_{j+1}-b_j$ take values zero and one. Their zeros occur at
\begin{equation}\label{zeros}
                    q_0=0,\qquad q_{i+1}=3+2(i+b_i).
\end{equation}
Indeed, the initial one is adjacent to the first block start.
After that, each adjacent pair of ones consists of the last digit
of a block for $1$ and the start of the next block. Before the
block for input position $p_i$ there are $1+p_i+i$ ones.
Its final one therefore has index $2+p_i+i$ among the ones,
starting at index zero.

Put $\alpha(m)=m-b_m=\#\{i:q_i<m\}$. We first prove
\begin{equation}\label{count3}
                           b_{i+j}\le b_i+b_j+2.
\end{equation}

Equivalently $\alpha(i+j)\ge r+t-2$ for $r=\alpha(i)$ and
$t=\alpha(j)$. This is immediate if $\min(r,t)\le2$.
Otherwise induction on $i+j$ gives
$b_{r+t-4}\le b_{r-2}+b_{t-2}+2$. By \eqref{zeros},
\[
     q_{r+t-3}\le q_{r-1}+q_{t-1}+1<i+j,
\]
as required.

We next show that whenever \(\omega_{i+j}=0\),
\begin{equation}\label{count4}
                           s_{i+j}\ge s_i+s_j-2 .
\end{equation}
Put \(r=s_i,\ t=s_j\). The claim holds if either count is zero or \(r+t\le2\). Otherwise \(i\ge p_{r-1}+1,\ j\ge p_{t-1}+1\). By \eqref{count3} and monotonicity,
\[
 p_{r+t-3}=r+t-2+2b_{r+t-3}
       \le r+t+2+2b_{r-1}+2b_{t-1}\le i+j .
\]
At equality the digit would be one. Thus the first \(r+t-2\) ones occur strictly before \(i+j\), proving \eqref{count4}.

\subsection{A failure gives an approximant}
Take \(0\ne v\in V_n\) and let \(m\) be its last nonzero index. We have \(1\le m<n\). Put
\[
       Z_i=X^{i-s_i}Y^{s_i},\quad W_i=i+(a-1)s_i,\quad
       F=\sum_{\omega_i=1}Z_i,\qquad G=\sum_{\omega_i=0}Z_i .
\]
Use weight \(x+ay\) on \(X^xY^y\), with \(\nu,D\) the minimum and maximum weights. Thus \(Z_i\) has weight \(W_i\). Define the Laurent polynomials
\[
 Q=\sum_i v_i Z_i^{-1},\qquad
 P=\sum_i v_i Z_i^{-1}\!\!\sum_{l<i,\ \omega_l=1}Z_l,\qquad
 C=\sum_i v_i Z_i^{-1}\!\!\sum_{l<i,\ \omega_l=0}Z_l .
\]
The prefix telescoping identity and \(\sum v_i=0\) give
\begin{equation}\label{count5}
             Q=(1-X)C+(1-Y)P,\qquad
             QG-C=-(1-Y)(CF-PG).
\end{equation}
Here \((1-X)G+(1-Y)F=1\). We have \(\nu(Q)=-W_m,\ \nu(C)=-W_m\), the latter from \(l=0\). Each term of \(C\) removes a nonempty block starting with zero and each term of \(P\) removes one starting with one. Thus
\[
                  D(C)\le-1,\qquad D(P)\le-a .
\]

For \(0\le j<m\), subtract the count identity at \(j\) from that at \(j+1\) and divide by \(T-1\). This gives
\[
             \sum_{\omega_{i+j}=1}v_i T^{A(i,j)}=0.
\]
The complementary sum for digit zero vanishes too. Since \(Z_{i+j}/Z_i=X^j(Y/X)^{A(i,j)}\), the terms of \(QG-C\) with offset \(j\) cancel. For each remaining term the digit at \(i+j\) is zero and \(j\ge m\), so \eqref{count4} gives
\[
       W_{i+j}-W_i=j+(a-1)(s_{i+j}-s_i)
                     \ge W_j-2(a-1)\ge W_m-2(a-1).
\]
Using the zero digit here matters. At \(i=j=52\) the count deficit is three and the digit at \(104\) is one.

Multiply the pair \((C,P)\) by \(Z_m\). By \eqref{count5} its error order \(t\) is at least \(2W_m-2(a-1)\). Its height \(H=\max(D(Z_m C)+2,D(Z_m P)+1+a/2)\) is at most \(W_m+1\). The minimum weight of the first component is zero. That of the second is one since the error order is at least $2-2(a-1)>1$ and \(\nu(F)=1,\ \nu(G)=0\). Divide out any common factor normalized to minimum weight zero. This preserves the order and cannot increase height. The formula $\Lambda=\sup L(R)$ now gives
\[
     \Lambda\ge\frac{t+3}{H}\ge
                  2+\frac{3-2a}{W_m+1}
                \ge 2+\frac{3-2a}{1+a(n-1)} ,
\]
as asserted.

\subsection{Alignment under substitution}
Write $x_k+a y_k=\lambda^k$ with integral coordinates. For $k\ge1$
the integer $x_k$ is even. Define
\[
              E_k(j)=x_k/2+b_j-b_{j+y_k}\qquad(j\ge0).
\]
We show that for each fixed $A>0$
\begin{equation}\label{alignsum}
      E_k(j)\ge0,\qquad \sum_{0\le j<A\lambda^k}E_k(j)=O_A(2^k).
\end{equation}
First $b_{y_k}=b_{y_k-1}=x_k/2-1$. This holds at $k=1$, and
\eqref{zeros} then gives $q_{y_k}=y_{k+1}-1$. Counting the
zeros below $y_{k+1}$ gives the next identity since
$y_{k+1}-x_{k+1}/2=y_k$. For $i\ge1$ we have
\[
 q_{i+y_k}-q_i=y_{k+1}-2E_k(i-1).
\]
Now $E_1\ge0$ by the bound on the differences. Assuming $E_k\ge0$,
write $y'=y_{k+1}$. The first $\alpha(j)$ zeros, with their
indices shifted up by $y_k$, all lie below $j+y'$, as do the
first $y_k$ zeros. Thus
\[
 E_{k+1}(j)=\alpha(j+y')-\alpha(j)-y_k
         =\#\{i\ge0:q_i\ge j,\ q_{i+y_k}<j+y'\}.
\]
In a sum over $0\le j<N$, the index zero contributes at most one.
Every $i\ge1$ contributes at most $2E_k(i-1)$, and it can
contribute only when $i\le N/\lambda+O(1)$. Indeed
$2b_i+1-ai$ is bounded by the prefix estimate in
Lemma~\ref{approx}, so $q_i=\lambda i+O(1)$ and
$y_{k+1}-\lambda y_k=\theta^k$. Iterating the resulting inequality
replaces $N$ after $k-1$ steps by $N/\lambda^{k-1}+O(1)$, with
a geometric sum of additive errors. This proves \eqref{alignsum}.

Consequently, for fixed $z\in\Z[a]$, $z>0$, write
$X_z+aY_z=\lambda^k z$ in integer coordinates. For
$0\le j\le A\lambda^k$ we have
\begin{equation}\label{alignb}
             b_{j+Y_z}=b_j+X_z/2
             \quad\text{apart from } O_{A,z}(2^k)\text{ exceptions}.
\end{equation}
Indeed $z$ is a fixed integral linear combination of $1$ and
$\lambda$. Apply the two shifts $y_k,y_{k+1}$ repeatedly, taking
positive steps first. The final shift is nonnegative for large
$k$ by conjugation, and all intermediate indices lie in a fixed
multiple of the original range. For a negative step apply the
positive-step identity at its lower endpoint. The union of the
exceptional sets has the asserted size.

\subsection{The converse and the dimension formula}
Put $c_0=(1+1/a)/2$. As $k\to\infty$ we claim
\begin{equation}\label{count6}
          n/(c_0\lambda^k)\to h>0\quad\Longrightarrow\quad
                   \dim V_n/(c_0\lambda^k)\to\mathcal P(h).
\end{equation}
Subtracting consecutive count equations, dividing by $T-1$ and evaluating at \(T=1\) for \(j<n-1\) shows that every element of \(V_n\) annihilates the first \(n-1\) columns of the ordinary Hankel matrix. Restoring one column costs at most one dimension, so $\dim V_n\le D_{1,1}(n)+1$. Apply Theorem~\ref{profilethm}. This gives the upper bound in \eqref{count6}, including equality at every zero of \(\mathcal P\).

Suppose $\mathcal P(h)>0$. The component containing $h$ comes
from \eqref{twopairs}. By multiplying the endpoints and $h$ by
a fixed power of $\lambda$ and subtracting that power's exponent
from $k$, we can use a lift past the last cancellation in
Lemma~\ref{exactheight}. This preserves \eqref{count6} by scaling. Denote
the resulting interval by $(H,B-H)$, where $H=H(R)=\hh(R)$
and $B=t(R)+3$. By \eqref{matrix} the denominator of $T^kR$
in the coordinates \eqref{coordinates} is $Q\circ\sigma^k$.
Normalize its constant term to one and write
\[
             Q_k=\sum_z d_z X^{x_z}Y^{y_z},\qquad
                  x_z+ay_z=\lambda^k z ,
\]
with integer coordinates, a fixed finite support \(z\in\Z[a]\) in \([0,H)\), and constant coefficient \(d_0=1\). Put \(l_z=x_z+y_z\). Since \(x_z-ay_z=\theta^k\overline z\), we have \(l_z=c_0\lambda^k z+O(\theta^k)\).

Here $d(Q)\le\max(d(C)+1,d(P)+a)<H$, and $v(Q)=0$.
We use the following alignment fact. For each \(z\) and \(i\) in a range \(0\le i\le C\lambda^k\), apart from \(O(2^k)\) exceptions,
\begin{equation}\label{count7}
                           Z_{i+l_z}=X^{x_z}Y^{y_z}Z_i .
\end{equation}
Indeed \eqref{alignb} gives \(b_{j+y_z}=b_j+x_z/2\) with this exceptional count. Thus \(p_{j+y_z}=p_j+l_z\). Use this at both ends of \(p_j<i\le p_{j+1}\) to get \(s_{i+l_z}=s_i+y_z\). Each such interval has length at most three, and the bounded initial exceptions do not affect the estimate.

Measure total degree by \(x+y\), allowing negative exponents. The lifted numerator \(P_k\) and the polynomial \(C_k\) in \eqref{matrix} have total degrees at most \(c_0\lambda^k H+O(1)\). The two errors \(Q_kF-P_k,\ Q_kG-C_k\) begin at total degree at least \(c_0\lambda^k B-O(1)\). Indeed the respective weight bounds are \(\lambda^k H\) and \(\lambda^k B-3\), and the transverse coordinates \(x-ay\) stay bounded on all supports. The latter follows from the bounded prefix coordinates and contraction by \(\theta\) plus bounded translations in each step of the lift. Now use \(x+y=c_0(x+ay)+(1-c_0)(x-ay)\).

Choose an integer \(r\) in
\begin{equation}\label{count8}
        c_0\lambda^k H+C_1\le r\le
             \min(n-1,c_0\lambda^k B-n-C_1)
\end{equation}
with \(C_1\) a sufficiently large fixed constant. There are \(c_0\lambda^k\mathcal P(h)+o(\lambda^k)\) choices. For each, the indices \(i_z=r-l_z\) are distinct and in \([0,n)\) eventually, by $0\le z<H$ and $l_z=c_0\lambda^k z+O(\theta^k)$. Except for \(O(2^k)\) choices of \(r\), \eqref{count7} gives \(X^{x_z}Y^{y_z}Z_{i_z}=Z_r\) for every \(z\).

For \(0\le j<n\), both products \(Q_kF,Q_kG\) vanish in total degree \(r+j\). Adding these layers gives
\[
    0=\sum_z d_z X^{x_z}Y^{y_z} Z_{i_z+j}
      = Z_r X^j\sum_z d_z (Y/X)^{A(i_z,j)} .
\]
These are precisely the identities for membership in \(V_n\). The vectors are independent since their last indices \(r\) are distinct. As \(2<\lambda\), this proves the reverse bound in \eqref{count6}. Every sequence of sizes tending to infinity has a subsequence
with $n/(c_0\lambda^k)$ convergent in $[1,\lambda]$ for suitable
$k$. Conversely, rounding $c_0 h\lambda^k$ realizes each such
limit $h$. Using $\sup_h\mathcal P(h)/h=1-2/\Lambda$ proves
\eqref{count2}. Combined with \eqref{count1} it proves the asserted equivalence.

\subsection{Why three moments suffice}
We prove that the counts of ones in blocks of any one length differ by at most three. For \(h\ge0\) let \(U_h,L_h\) be the largest and smallest values of \(b_{i+h}-b_i\). We need
\begin{equation}\label{count9}
                            U_h\le L_{h+2}+1.
\end{equation}

Induct on \(h\). A failure of \eqref{count9} means that some length-\(h\) interval contains \(t\) zeros of the differences, and some length-\((h+2)\) interval contains at least \(t+4\). Thus \(t+1<h\). The interval with fewer zeros fits strictly between two zeros \(t+1\) gaps apart, unless it begins at zero, in which case its length is at most \(q_t\). Taking account of the exceptional first gap gives
\[
 h\le\max\{2t+2+2b_t,\ 2t+1+2U_{t+1}\},\qquad
 h+2\ge\min\{2t+8+2b_{t+2},\ 2t+7+2L_{t+3}\}.
\]
Here the lower bound is the span of \(t+4\) zeros including both endpoints. By induction \(L_{t+3}\ge U_{t+1}-1\). The second lower term therefore exceeds either upper term plus two. The first lower term exceeds the first upper term plus two by monotonicity. It exceeds the second upper term plus two since \(b_{t+2}\ge b_{t+3}-1\ge U_{t+1}-2\). This proves \eqref{count9}, including the small cases where \(t+1<h\) cannot hold.

Now a block with \(r\) ones has length at most \(r+1+2U_{r+1}\). Indeed one can fit it strictly between two ones \(r+1\) gaps apart, or bound its length by \(p_r\) if it begins before the first one. A block with \(r+4\) ones has length at least \(r+4+2L_{r+3}\) by the span of those ones. The latter is strictly larger by \eqref{count9}. Thus at most four different counts occur at any given length. A distribution on at most four known points is determined by its mass and first three moments by the Vandermonde determinant. The count deficit at \(52,52\) shows the bound of three on the difference of counts is attained.

\subsection{Finite example}
The supplementary program \texttt{lambda-counts-check.py} certifies \(V_n=0\) over the rationals through \(n=1024\), by reduction modulo 1009. Modulo two the first relation occurs at size 58, with support
\[
                    3,\ 13,\ 23,\ 27,\ 37,\ 47,\ 51,\ 57 .
\]
At every length through 57, each count occurs an even number of times on these eight starts. A rational relation would require one fixed set of signed weights adding to zero in every count class at every length. No such relation exists there. The program processes lengths in
increasing order and uses the first possible start as pivot in each
new column. After length $j$, pivots in rows $0,\ldots,j$ certify
independence of those rows using only the observations available
at size $j+1$. A nonzero minor modulo 1009 is nonzero over $\Q$.

\subsection*{Contributions and verification}
The author posed the question of the optimal digit bound and
directed the investigation. OpenAI Codex developed the proofs
and finite calculations and drafted the manuscript. The supplement
contains the rank calculation above, the programs and gap records
for Appendix~\ref{projection}, and Lean proofs of selected descent
inequalities with the constants of an earlier bound. The transfer
theorem, the polynomial identities, the Hankel and recovery
arguments and the computation in the appendix have not been
formally verified.

\appendix
\section{Bounding the common exponent}\label{projection}

We first give a finite algorithm for approximating $\Lambda$.
We then prove the explicit bound in Theorem~\ref{common} using
two computations over a finite field. Heights and orders below
refer to \eqref{coordinates}. A \emph{witness} means an approximant
with $t>1$ and $L(R)>2$. Thus any violation of \eqref{question}
is a witness, and a witness need only violate that inequality
after lifting.

\begin{proposition}\label{exclusion}
There is no witness of height $H\le3200$.
\end{proposition}

\subsection{From a height cutoff to an exponent bound}
Write $u=\wt$ and $e=e(R)$. By \eqref{infty}, every witness satisfies
\begin{equation}\label{cutoff}
 t>T_e(H):=2H-3-b_e,\qquad
 b_e=3a-4+(2-a)e\ge2(H-\hh).
\end{equation}
Indeed, bound all terms after the first in the sum by the full
geometric tail. If $e(R)=e(T(R))=0$ we can use $0.072$ in place
of $b_e$, by starting the tail at the third term.
Also $H\ge 2+a/2$.

Suppose $N\ge8$ and let $M_N$ be the supremum of $2$ and the
$L(R)$ of witnesses of height at most $N$. Then
\begin{equation}\label{tailbound}
 M_N\le\Lambda\le\max\left(M_N,2+\frac{3a-3}{N-(a-1)}\right).
\end{equation}
Indeed an odd witness with $H>N$ has a preimage of order greater
than one by Lemma~\ref{parity}, \eqref{lift} and
$t>2H-3-2(a-1)>\lambda+3s$. Its height is at most $(H+1)/\lambda$
and its $L$ is unchanged. Thus we reach height at most $N$ or a
nonodd witness still above $N$. In the latter case
Lemma~\ref{parity} gives
\[
 L-2\le\frac{1+b_e-(2-a)e}{H-(a-1)}
       =\frac{3a-3}{H-(a-1)}.
\]
This proves \eqref{tailbound}. Proposition~\ref{exclusion} with
$N=3200$ therefore implies the stated numerical bound.

\subsection{A bound in the conjugate direction}
For two pairs $(C,P),(C^\prime,P^\prime)$ as in \eqref{coordinates}, the second possibly unreduced, put \(D=CP'-PC'\). Assume the second pair has minimum weights at least 0 and 1, respectively, allowing zero components. Its nominal height is \(H'=\max(d(C')+2,d(P')+\lambda/2)\). Then
\[
 v(D)\ge\min(t,t'),\qquad d(D)\le H+H'-3-a/2 .
\]
Indeed \(DG=C'(CF-PG)-C(C'F-P'G)\), and \(v(G)=0\). The other bound follows by taking degrees. If both pairs have \(e=1\), their common specialization condition is
\[
 C(Z,Z^2)+(1+Z)P(Z,Z^2)=0 .
\]
When both flags are one, \(Y-X^2\) divides \(D\). If \(D\ne0\), this further gives \(v(D)\le d(D)-(2-a)\).

In particular, suppose \(H'\le H+a-1\), both orders are greater than \(T_e(H)\), and the second pair obeys the displayed specialization whenever \(e=1\). Then \(D=0\), because
\[
  H+H'-3-a/2-(2-a)e
       \ \le\ T_e(H)-(5-7a/2)<T_e(H).
\]
The margin \(5-7a/2\) is positive. The reduced original pair therefore divides the second pair, in the sense that \((C',P')=M(C,P)\) for a Laurent polynomial \(M\). This uses coprimality in a unique factorization domain.

\begin{lemma}\label{width}
If $t>T_e(H)$ and $m=\lceil H\rceil$, the range of $u$ on the
combined supports of $C,P$ has length at most $9(7m+24)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{approx} all prefix monomials of $F,G$ have
$-5\le u\le1$.
Let \(A\) be the smallest \(u\) in the two original supports, \(M_0=7m+24\) and \(B=A+9M_0\). Suppose the width exceeds \(9M_0\). Use the monomial translations
\[
     (i,j)=(\lceil ak\rceil,-k),\qquad
     0\le k<3M_0,\qquad 0\le\lceil ak\rceil-ak\le a-1 .
\]
There are at least \(M_0\) such translations. For any three successive \(k\), the points \(-ak\bmod 1\) on the circle are translates of \(0,2-a,3-2a\). Their largest circular gap is \(a-1\). Thus each triple meets the closed interval \([0,a-1]\). The \(u\) coordinates of the chosen translations are distinct, nonnegative and less than \(9M_0\).

Translate the pair by each of these monomials and then delete all terms with \(u>B\) in both components. The truncated pairs are linearly independent. Their smallest \(u\)'s are distinct and all have survived. Each pair still has minimum weights at least \(0,1\) and nominal height at most \(H+a-1\).

We can make a nonzero rational linear combination of the truncated pairs with order greater than \(T_e(H)\) and with the required specialization if \(e=1\). To see this, count the possible equations on its coefficients.

\begin{enumerate}
\item Before truncation all error coefficients of weight \(\le T_e(H)\) vanish, since each translation has nonnegative weight. After truncation the only such coefficients that can have changed from zero lie in
   \[
             1\le w\le 2H,\qquad B-5<u\le B+1 .
   \]
   The lower edge in \(u\) follows from the deleted part, the upper edge from the retained part. Since \(j=(w-u)/(2a)\), the number of possible integer \(j\)'s is at most \((2H+5)/(2a)+1\). For each \(j\) there are at most seven choices of \(i\). This costs at most \(5m+21\) homogeneous equations.
\item If \(e=1\), impose the condition $C(Z,Z^2)+(1+Z)P(Z,Z^2)=0$ as well. Each full translate satisfies it. A nonzero coefficient of a truncated specialization must receive contributions both from a retained term and from a deleted term of that translate. The specialized exponent of a monomial is
   \[
             i+2j=(1+a)w/2-(a-1)u/2 ,
   \]
   with a possible additional 1 in the \(P\) part. The retained terms give a lower bound \(-(a-1)B/2\). For the deleted terms use \(w\le H-\lambda/2+a-1\) and the possible extra 1. Their exponents are less than \(-(a-1)B/2+(1+a)H/2\). The overlap costs at most \(2m+1\) equations.
\end{enumerate}
The total is at most \(7m+22<M_0\). A nonzero solution gives a nonzero pair by linear independence. The determinant estimate makes this new pair a Laurent polynomial multiple of the original one. But the new support lies in \([A,B]\) in the \(u\) coordinate. Multiplication by a nonzero Laurent polynomial cannot decrease the width of a pair, since both extreme \(u\) coordinates add under multiplication. This contradiction proves the lemma.
\end{proof}

This gives a finite algorithm for $M_N$ for every integer $N$.
Since the support contains the origin, take the lattice box
$0\le w\le N$, $|u|\le9(7N+24)$. Enumerate $K\le N$ of the
forms $w+2,w+\lambda/2$ from this box. For each $e=0,1$ allow
$C,P$ there with $0\le w_C\le K-2$, $1\le w_P\le K-\lambda/2$,
and fix the constant coefficient of $C$ at one. Impose the
vanishing of $CF-PG$ through weight $\max(1,T_e(K))$ and, for
$e=1$, the specialization condition above. This is a finite
rational linear system. All solutions give the same fraction by
the determinant estimate with upper height $K$ for both. Reduce
any solution and compute its actual $H,t,\hh,L$. For $\hh$,
stop when the decreasing slope of $\sigma^j(Z,Z^2)$ falls below
every slope greater than $a$ at which two monomials of $Q$
coincide. There are only finitely many candidates, by the proof of
Lemma~\ref{exactheight}. Taking the maximum with two gives $M_N$.
In particular \eqref{tailbound} computes $\Lambda$ to arbitrary
precision. It gives a stopping rule for the exact value if
$\Lambda>2$.

\subsection{Four families of equalities}
We use four pairs with $t+3=2K$, where $K$ is their height.
\[
\begin{array}{ccccc}
 C&P&K&t&Q\\ \hline
 1&0&2&1&1-X\\
 1&X&2+a/2&1+a&1-XY\\
 1-Y&X&2+a&1+2a&1-Y\\
 1-X+XY&X-X^2+XY&3+a&3+2a&1-X+XY-XY^2
\end{array}
\]
The orders follow by retaining terms through weight $3+2a$ in
$F,G$. For coprimality of the last pair use
$C-P/X=Y(X-1)$ and $C(1,Y)\ne0$. The first row is an auxiliary
pair outside the $t>1$ convention. The matrix and order identities
apply directly to its first lift, with $d(0)=-\infty$.
No denominator vanishes identically on any positive monomial
curve, by its constant term. Thus each family continues with
$K$ multiplied by $\lambda$ at every step and $\hh=K$.

There is no witness with $e=0$ and
$K-0.464\le H\le K+0.707$ for any such $K$. Both $2K-3$ and
$2H-3-0.243$ exceed $H+K-3-a/2$, and $3a-4<0.243$. The
determinant estimate forces coincidence, which is impossible.

\subsection{Keeping the specialization constraint}
For the rest of the appendix suppose a witness has $H\le3200$.
Use $b=b_e$ or the smaller bound allowed by \eqref{cutoff}.
We use $U,V,B$ locally for the following auxiliary series and
polynomial.
For \(e=0\) set \(Z=C,\ U=F,\ V=G\). For \(e=1\) set
\[
 B=Y/X^2+Y^3/X^5,\qquad K=1-X^2/Y,\qquad
 Z=(C+BP)/K,\qquad U=KF,\qquad V=G+BF .
\]
On \(Y=X^2\) we have \(B=1+X\). Hence the numerator of \(Z\) vanishes there, by the definition of \(e\), and \(Z\) is Laurent polynomial. In both cases
\[
\begin{gathered} ZU-PV=CF-PG,\qquad v(Z)=0,\\
 d(Z)\le H-W_0,\quad d(P)\le H-W_1,
 \quad W_0=2+e(2-a),\quad W_1=1+a/2.\end{gathered}
\]
Indeed \(v(B)>-1,\ d(B)=a-2<W_1-2\), and \(v(K)=0,\ d(K)=2-a\). This step saves \(2-a\) in the first degree bound precisely when the allowed loss \(b\) increases by \(2-a\).

All monomials of \(U,V\) have \(|u|\le15\), using \(-5\le u\le1\) for the original prefixes. The combined range of \(u\) for \(Z,P\) has length at most
\[
 W=63H+289.
\]
Indeed Lemma~\ref{width} bounds the original width by \(9(7\lceil H\rceil+24)\). Adding \(BP\) can extend the lower end by at most \(5+3a<10\), and division by \(K\) cannot extend either end since its two \(u\) coordinates are \(0,2+a\).

\subsection{A rational direction close to the weight}
Work over \(\mathbb F_p\), \(p=998244353\), and specialize
\[
      X=5719349\,z^{408},\qquad Y=8123419\,z^{577}.
\]
The exponent of a monomial becomes \(D w+E u\), where
\[
 D=(408+577/a)/2,\quad E=408-D,\qquad
 408<D<408.000307.
\]
Use lower case \(f\) for the specialized quotient \(U/V\). The denominator has constant coefficient one, and \(f\) starts at degree 408.

Here is why a nontrivial pair survives, even when a denominator vanishes under specialization. First scale \(Z,P\) together to primitive integral coefficients and reduce modulo \(p\). If both project to zero, divide both in the Laurent ring by the kernel generator. This is the binomial for the relation between \(X^{577}\) and \(Y^{408}\), multiplied by a Laurent unit to have minimum weight zero. The kernel is principal because 408 and 577 are coprime, as is also seen by changing to a unimodular monomial basis. Repeat until at least one projects to a nonzero polynomial. The procedure terminates by factorization.

These divisions preserve lower bounds on \(v\) of each component and of the error, do not increase the degrees, and cannot increase the combined \(u\)-width. The error assertion follows by multiplying the new formal error by the removed factor, since minimum weights add. It holds as well if the reduced error is identically zero. All comparisons of weighted supports concern the pair after these divisions.

Let \(A\) be the least \(Eu\) in the combined support. Multiply both projections by \(z^{-\lceil A\rceil}\), obtaining polynomials \(q,h\). Their degrees are bounded by \(D(H-W_i)+|E|W\), with \(i=0,1\) respectively. Their error satisfies
\begin{equation}\label{projord}
             \operatorname{ord}(qf-h)>408(2H-3-b)-2 .
\end{equation}
In fact every term remaining in the bivariate error has \(w>2H-3-b>0\) and \(Eu\ge A-15|E|\). The common translation costs less than one further unit. All projected series used here are well defined since the prefixes have bounded \(u\).

\subsection{Consecutive singular matrices}
Use the following table, with $s$ now denoting a shift and
$d_*=\lfloor408(H-W_0)+c\rfloor$.
\[
\begin{array}{ccccccc}
e&\text{Height}&\text{Extra condition}&b&c&s&g\\\hline
0&H\le64&e(T(R))=0&0.072&2&121&250\\
1&H\le64&--&2a-2&2&360&180\\
0&16\le H\le3200&--&3a-4&64&121&56\\
1&16\le H\le3200&--&2a-2&64&360&56
\end{array}
\]
We have \(0.000307(H+W)<c\), and \(408(W_0-W_1)<s-1\). Thus
\[
 0\le d_*,\qquad \deg q\le d_*,\quad \deg h\le d_*+s-1.
\]
The inequality \(2c+g+s-1+2<408(2W_0-3-b)\) holds in each row, so \eqref{projord} gives order greater than \(2d_*+g+s-1\). In particular \(q\ne0\).

Write \(f_j=[z^j]f\). At all sizes
\begin{equation}\label{projrange}
                 d_*+1\le n\le d_*+g
\end{equation}
the matrix \((f_{s+i+j})_{0\le i,j<n}\) must be singular. Indeed the coefficients of \(q\) in reverse order from degree \(d_*\) down to zero, padded by zeros to length \(n\), give a nonzero null vector. Its row products are the coefficients of \(qf\) from \(s+d_*\) to \(s+d_*+n-1\), all beyond the end of \(h\) and zero by \eqref{projord}.

\subsection{The two lists of gaps}
Include index zero and record the sizes with nonzero determinant
through $1{,}320{,}000$. The last size is nonsingular in both
calculations and exceeds every $d_*+g$ in the table. The results
of the two polynomial Euclidean algorithms are as follows.
\[
\begin{array}{cccc}
 e&s&\text{Positive nonsingular sizes}&\text{Largest gap}\\ \hline
 0&121&1{,}310{,}255&289\\
 1&360&1{,}318{,}079&120
\end{array}
\]
For \eqref{projrange} to hold, consecutive nonzero sizes \(r,r'\) must satisfy
\[
                 r\le d_*,\qquad d_*+g<r'.
\]
Only differences exceeding \(g\) matter. For \(e=1\) no gap qualifies within either applicable range. For \(e=0\) there are 11 potentially relevant gaps in the small range and 17 in the large range, with some counted twice. Every such gap has \(r'-r\le289\), and for each one
\[
        |r-408(K_*-2)|<1,\qquad
        K_*\in\lambda^j\{2,\ 2+a/2,\ 2+a,\ 3+a\},\quad 0\le j\le6 .
\]
The check uses rational enclosures of \(a\) of width \(10^{-12}\). Consequently
\[
      K_*-\frac{1+c}{408}<H<K_*+\frac{290-c-g}{408}.
\]

For both applicable rows this lies within
$[K_*-0.464,K_*+0.707]$, excluded by the four families above.
The remaining case $H<16$, $e(R)=0$, $e(T(R))=1$ would give a
witness of height $\lambda H<64$ with flag one, already excluded.
This proves Proposition~\ref{exclusion}.

\subsection{Reproducing the lists}
For the indicated shift form the proper Laurent series
$W(z)=z^{s-1}f(1/z)$ at infinity. It starts with negative powers
since $s<408$. Its polynomial continued fraction gives the desired
indices as the cumulative degrees of the quotients after the
initial zero. Here is the argument, also valid for finite
truncations. Write $P_j/Q_j$ for the convergents starting with
$0/1$, and $d_j=\deg Q_j$. The two-term recurrence gives unit
adjacent determinants and
$\deg(Q_jW-P_j)=-d_{j+1}$, by inserting the next complete quotient
in the recurrence. A nonzero polynomial $Q$ of degree below
$d_{j+1}$ cannot give $\deg(QW-P)<-d_{j+1}$. Cross multiplication
with $P_j/Q_j$ would give a polynomial of negative degree, forcing
a multiple of the convergent pair, which cannot improve the error.

A size $n$ is singular exactly when some nonzero $Q$ of degree
less than $n$ kills the coefficients of $z^{-1},\ldots,z^{-n}$
in $QW$. For $d_j<n<d_{j+1}$ take $Q_j$. For $n=d_{j+1}$ the
preceding bound forbids such a polynomial. If the continued
fraction terminates, its final denominator works for all larger
sizes.

The supplementary program \texttt{project.cpp} reverses the two
input polynomials at a common length, shifts the numerator by
$s-1$ and computes the quotients by a divide-and-conquer
Euclidean algorithm. Coefficients through $2N+s$ of the inputs
suffice for indices through $N$.
For clarity, two proper fractions differing by order greater than \(2n\) at infinity give the same complete polynomial quotients up to cumulative degree \(n\). While the next reciprocal has degree \(k\le n\), inversion loses \(2k\) places of agreement, so its polynomial part is fixed and the remaining budget becomes \(n-k\). If the first \(n\) coefficients vanish, no quotient is needed. Thus for denominator degree \(b>2n\) we may drop the lowest \(b-2n\) coefficients of both inputs and shift down by that amount. A recursive call with half the budget returns its unimodular matrix. Apply it to the current inputs, take one more step when allowed, and recurse on the remainder of the budget. This explains the truncation and the step crossing the midpoint in the supplied program.

The files \texttt{p408a} and \texttt{p408b} list every gap of
length at least 30 and the final totals. The separate program
\texttt{check-projection.py} verifies the numerical inequalities
and the coverage of the possible gaps from those records. The
records themselves depend on the Euclidean calculation. There
is no assertion about gaps beyond the finite range used here.

\end{document}